\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{microtype,xurl}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Lean Certificate for the Single Source Unsplittable Flow Cost Counterexample},pdfauthor={Arthur Freitas Ramos; David Barros Hulak; Ruy J. G. B. de Queiroz},pdfsubject={Exposition of a finite source-based counterexample certificate},pdfkeywords={unsplittable flow, Goemans cost conjecture, Rybin counterexample, Lean 4, Mathlib}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\decl}[1]{\nolinkurl{#1}}
\newcommand{\source}[2]{\href{https://github.com/Arthur742Ramos/dinitz-garg-goemans-counterexample-lean/blob/cc7284cf415fc2a773f00d400319ef39663c277a/#1}{#2}}

\title[Unsplittable flow cost certificate in Lean]{A Lean Certificate for the Single Source Unsplittable Flow Cost Counterexample}
\author{Arthur Freitas Ramos}
\author{David Barros Hulak}
\author{Ruy J. G. B. de Queiroz}
\thanks{Author ORCID identifiers: Arthur Freitas Ramos,
\href{https://orcid.org/0009-0003-3568-0325}{0009-0003-3568-0325}; David Barros Hulak,
\href{https://orcid.org/0009-0002-8056-1774}{0009-0002-8056-1774}; Ruy J. G. B. de Queiroz,
\href{https://orcid.org/0000-0003-1482-0977}{0000-0003-1482-0977}.}
\thanks{Copyright 2026 the authors. Licensed under \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}.}
\date{October 1, 2026}
\begin{document}
\begin{abstract}
We explain a standalone Lean 4 and Mathlib verification of the finite
counterexample announced by Dmitry Rybin to the cost-preserving
single-source unsplittable-flow conjecture. The instance has seven
vertices, nine directed arcs, and three terminal demands. An exact
rational path flow saturates every arc, has cost $58$, and has largest
demand $15$. Exhaustive graph-path classification reduces every
unsplittable routing to two choices per terminal. Three backbone-arc
inequalities force any routing with load at most the fractional load
plus $15$ to use at least two paid routes, each costing $30$.
Thus every such routing costs at least $60$, ruling out cost
preservation even with a non-strict congestion bound. We present the
numerical certificate, its graph realization, and the boundary between
the pinned proved implementation and its statement-only verification
interface. The contribution is an exposition of a source-based formal
certificate; no new counterexample, first formalization, or general
rounding algorithm is claimed.
\end{abstract}
\maketitle
\raggedbottom

\section{The cost question and the certified result}

In single-source unsplittable flow, a terminal's entire demand must be
sent along one path from a common source. Dinitz, Garg, and Goemans
established a rounding theorem with additive congestion bounded by the
largest demand \cite{DGG1999}. The cost-enhanced conjecture attributed to
Goemans additionally asks that the rounded flow cost no more than the
given fractional flow. We use the explicit formulation in
Traub, Vargas Koch, and Zenklusen, Conjecture~1.3 \cite{TVZ2026}.
The 1999 paper is background for the congestion theorem; it is not
used here as a source for the wording of the cost conjecture.

For the positive-demand subcase sufficient here, take a finite directed
graph $G=(V,A)$, source $s$, distinct terminals $t_k$ different from $s$,
positive demands $d_k$, a feasible
nonnegative fractional flow $x$, and nonnegative per-unit arc costs
$c_a$, put $D=\max_k d_k$. The existential cost-preserving assertion is
that paths $P_k$ from $s$ to $t_k$ can be selected so that, for every arc,
\begin{equation}\label{eq:weak}
 y_a:=\sum_{k:a\in P_k}d_k\ \le\ x_a+D,
 \qquad \sum_{a\in A}c_ay_a\ \le\ \sum_{a\in A}c_ax_a.
\end{equation}
Conjecture~1.3 also asserts polynomial-time computation. Refuting its
existential part suffices to refute that stronger claim, without
formalizing a computational model. The cited formulation permits zero
demands; our witness satisfies the stricter positivity condition of
the Lean interface. A strict variant replaces the first
inequality by $y_a<x_a+D$. We call the two bounds weak and strict only
to distinguish $\le$ from $<$; the cited cost conjecture uses $\le$.

Rybin announced the counterexample on July~22, 2026, and made the
discovery session public \cite{Rybin2026,RybinSession}. The same
finite certificate is formalized in Isabelle/HOL in the Archive of
Formal Proofs (AFP) by Ramos, Hulak, and de Queiroz \cite{AFP2026}.
The Lean repository discussed here is a separate reimplementation
\cite{LeanArtifact}, not a translation imported from Isabelle. Other
Lean verifications by Jason Hickey and by DiscreteAlias are also
publicly available \cite{Hickey2026,DiscreteAlias2026}. We make no
priority claim relative to these developments and no claim to discovery.

All references to the present Lean source mean revision
\nolinkurl{cc7284cf415fc2a773f00d400319ef39663c277a}.
The seven selected declarations are registered in Palomar as
\href{https://palomar-registry.org/entry?id=PALOMAR-2026-08-29-000003\&version=1}{PALOMAR-2026-08-29-000003, version 1}
\cite{Palomar2026}. The mathematical core is the following finite statement.

\begin{theorem}\label{thm:main}
There is a seven-vertex, nine-arc single-source instance with three
demands and a feasible fractional flow $x$ of cost $58$, with $D=15$,
such that every unsplittable routing satisfying $y_a\le x_a+15$ on
every arc has cost at least $60$. Consequently neither the weak
cost-preserving assertion nor its strict variant holds universally.
\end{theorem}

The selected formal theorem proves this over $\Q$. Its graph-path
classification ensures that the finite route model covers every
source-to-terminal path in the actual graph. The corresponding
real-valued counterexample follows from the same integer data and
finite inequalities. That interpretation is explained below; a
general rational-to-real transfer theorem is not part of this snapshot.

\section{The finite path flow interface}

The generic structure \decl{PathFlowInstance} has commodity, route,
and arc carrier types $K,R,A$. It records an admissibility predicate
$\mathrm{Adm}(k,r)$, demands $d_k\in\Q$, capacities $u_a\in\Q$,
costs $c_a\in\Q$, and an incidence predicate $U(k,r,a)$.
The generic interface is an abstract incidence model: graph endpoints
and path validity are established separately for the concrete witness.
With finite $K$ and $R$, fractional route amounts $f_{kr}$ induce
\begin{equation}\label{eq:fload}
 x_a(f)=\sum_{k\in K}\sum_{r\in R}
    \begin{cases}f_{kr}&U(k,r,a),\\0&\text{otherwise},\end{cases}
 \qquad C(f)=\sum_{a\in A}c_ax_a(f).
\end{equation}
The latter sum requires finite $A$. The maximum demand additionally
requires nonempty $K$ and is the maximum of the finite demand image.

\begin{definition}
An instance is well formed if every demand is positive, every commodity
has an admissible route, and every capacity and cost is nonnegative.
A fractional routing $f$ is feasible if the instance is well formed,
$f_{kr}\ge0$, inadmissible routes have amount zero,
$\sum_r f_{kr}=d_k$ for every $k$, and $x_a(f)\le u_a$ for every $a$.
\end{definition}

An unsplittable routing is a function $q:K\to R$ with
$\mathrm{Adm}(k,q(k))$ for every $k$. Its arc load and cost are
\begin{equation}\label{eq:uload}
 y_a(q)=\sum_{k\in K}
   \begin{cases}d_k&U(k,q(k),a),\\0&\text{otherwise},\end{cases}
 \qquad C(q)=\sum_{a\in A}c_ay_a(q).
\end{equation}
The definitions \decl{weakDggRounding} and \decl{strictDggRounding}
combine admissibility, the corresponding congestion inequality relative
to $x(f)$, and $C(q)\le C(f)$. Their existential versions quantify over
$q$. The reference load is the specified fractional flow, not an
arbitrary capacity upper bound. In this witness $x_a(f)=u_a$ on every
arc, so the two numerical formulations coincide.

The finite universal negation in the registered theorem uses the
specific carrier types with three commodities, two route choices, and
nine arcs. It is already enough to contradict an assertion quantified
over all graph instances, because the witness is realized by a genuine
graph and its routes are exhaustive. The code does not establish a
generic equivalence between arbitrary incidence structures and graphs.

\section{The graph and the fractional witness}

Let
\[
 V=\{s,u,v,w,t_1,t_2,t_3\},\qquad
 (d_1,d_2,d_3)=(15,10,15).
\]
The directed arcs and all numerical data are given in Table~\ref{tab:arcs}.
Figure~\ref{fig:graph} draws the same endpoint relation. The terminal
vertices have no outgoing arcs. The ordering
$s,u,v,w,t_1,t_2,t_3$ places every arc forward, so the graph is acyclic.
All endpoints are distinct on each arc, and no ordered endpoint pair
is repeated. These observations are immediate properties of the data;
separate generic graph simplicity or acyclicity theorems are not selected
in this formalization.

\begin{table}[ht]
\centering
\caption{The complete arc data. The displayed fractional load equals capacity.}
\label{tab:arcs}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{lrrr}
\toprule
Arc $a$ & Capacity $u_a$ & Fractional load $x_a$ & Unit cost $c_a$\\
\midrule
$s\to t_1$ &10&10&2\\
$s\to t_2$ &6&6&3\\
$s\to u$ &24&24&0\\
$u\to v$ &14&14&0\\
$u\to t_3$ &10&10&2\\
$v\to t_1$ &5&5&0\\
$v\to w$ &9&9&0\\
$w\to t_2$ &4&4&0\\
$w\to t_3$ &5&5&0\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,vertex/.style={circle,draw,inner sep=3pt},scale=0.95]
\node[vertex] (s) at (0,0) {$s$};
\node[vertex] (u) at (2.2,0) {$u$};
\node[vertex] (v) at (4.4,0) {$v$};
\node[vertex] (w) at (6.6,0) {$w$};
\node[vertex] (t1) at (4.4,1.7) {$t_1$};
\node[vertex] (t2) at (6.6,2.4) {$t_2$};
\node[vertex] (t3) at (6.6,-1.7) {$t_3$};
\draw[->] (s)--(u); \draw[->] (u)--(v); \draw[->] (v)--(w);
\draw[->] (v)--(t1); \draw[->] (w)--(t2); \draw[->] (w)--(t3);
\draw[->] (s) to[out=55,in=180] (t1);
\draw[->] (s) to[out=90,in=160] (t2);
\draw[->] (u) to[out=-45,in=180] (t3);
\end{tikzpicture}
\caption{The seven vertices and nine arcs. Numerical labels are in
Table~\ref{tab:arcs}; the drawing asserts only the endpoint relation.}
\label{fig:graph}
\end{figure}

For each terminal there is one paid route $E_k$ and one free route $Z_k$:
\begin{align*}
E_1&=(s,t_1),& Z_1&=(s,u,v,t_1),\\
E_2&=(s,t_2),& Z_2&=(s,u,v,w,t_2),\\
E_3&=(s,u,t_3),& Z_3&=(s,u,v,w,t_3).
\end{align*}
Here vertex lists abbreviate the consecutive directed arcs. The names
paid and free refer to total route cost, not to disjointness: $E_3$
and $Z_3$ both use $s\to u$.

\begin{lemma}\label{lem:paths}
Every directed source-to-$t_k$ path is exactly $E_k$ or $Z_k$.
\end{lemma}
\begin{proof}
From $w$ a nonempty path goes directly to $t_2$ or $t_3$ and then stops.
From $v$ it goes to $t_1$ or to $w$; from $u$ it goes to $t_3$ or to $v$;
from $s$ it goes to $t_1$, $t_2$, or $u$. Following these alternatives
gives precisely the six displayed terminal paths. There are no
additional continuations from any terminal.
\end{proof}

The formal predicate \decl{edgePath} is recursive on a list of arcs.
It checks each tail against the current vertex, advances to the head,
and accepts the empty list exactly when the current and final vertices
agree. It does not assume vertex simplicity. The proof classifies all
such lists from each terminal, then from $w,v,u,s$, and obtains
\decl{allSourceTerminalPaths}. Thus no longer walk, omitted splice,
or additional source-to-terminal route escapes the two-choice model.

The fractional route amounts are
\[
\begin{array}{c|rr|r}
 k&f_{k,E_k}&f_{k,Z_k}&d_k\\\hline
 1&10&5&15\\
 2&6&4&10\\
 3&10&5&15
\end{array}
\]
They are all nonnegative and meet the three demands. Summing their
incidences gives Table~\ref{tab:arcs}, proving feasibility and saturation.
For example the backbone loads are $5+4+10+5=24$ on $s\to u$,
$5+4+5=14$ on $u\to v$, and $4+5=9$ on $v\to w$.
As an arc-flow check, the source outflow is $10+6+24=40$; conservation
at $u,v,w$ is respectively $24=14+10$, $14=5+9$, and $9=4+5$.
The terminal inflows are $15,10,15$. Only three arcs have positive cost,
so
\begin{equation}\label{eq:58}
 C(f)=2\cdot10+3\cdot6+2\cdot10=58,
 \qquad D=\max\{15,10,15\}=15.
\end{equation}
The corresponding Lean facts are \decl{fractionalLoadEqCapacity},
\decl{splitFlowFeasible}, \decl{fractionalCostValue}, and
\decl{counterexampleMaximumDemand}.

\section{The obstruction to cost preserving rounding}

Let $z_k$ be $1$ if $q$ selects $Z_k$, and $0$ if it selects $E_k$.
Every paid route contributes $30$: its cost is respectively
$15\cdot2$, $10\cdot3$, or $15\cdot2$. Every free route contributes
zero. Hence
\begin{equation}\label{eq:costcount}
 C(q)=30\bigl(3-z_1-z_2-z_3\bigr).
\end{equation}
The crucial shared-arc loads are
\begin{equation}\label{eq:backbone}
 y_{su}=15z_1+10z_2+15,\quad
 y_{uv}=15z_1+10z_2+15z_3,\quad
 y_{vw}=10z_2+15z_3.
\end{equation}
The constant $15$ in $y_{su}$ comes from terminal $t_3$ on either route.

\begin{lemma}\label{lem:two}
If $y_a(q)\le x_a+15$ on every arc, then at most one free route is
selected, and at least two paid routes are selected.
\end{lemma}
\begin{proof}
If $Z_1,Z_2$ are selected, then $y_{su}=40>24+15=39$.
If $Z_1,Z_3$ are selected, then $y_{uv}\ge30>14+15=29$.
If $Z_2,Z_3$ are selected, then $y_{vw}=25>9+15=24$.
Any selection of at least two free routes contains one of these pairs,
so it violates a congestion inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The preceding fractional witness is feasible and has cost $58$.
By Lemma~\ref{lem:paths}, every unsplittable graph routing is represented
by the three binary choices. Lemma~\ref{lem:two} and
\eqref{eq:costcount} give $C(q)\ge60>58$ for any weakly bounded
routing. Thus no routing can satisfy both inequalities in
\eqref{eq:weak}. A strict congestion bound implies the weak bound,
so the strict cost-preserving assertion fails as well.
\end{proof}

Table~\ref{tab:routings} is an exhaustive numerical cross-check.
Its excess column means $\max_a(y_a-x_a)$, so weak congestion feasibility
is exactly excess at most $15$. All four feasible assignments actually
have excess strictly below $15$. This also shows that the obstruction
is the cost requirement, rather than a lack of any bounded routing.

\begin{table}[ht]
\centering
\caption{All eight routing assignments, computed from the arc incidences.}
\label{tab:routings}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{cccrrc}
\toprule
$t_1$&$t_2$&$t_3$&Cost&Maximum excess&Bound $\le15$\\
\midrule
$E_1$&$E_2$&$E_3$&90&5&Yes\\
$E_1$&$E_2$&$Z_3$&60&10&Yes\\
$E_1$&$Z_2$&$E_3$&60&6&Yes\\
$E_1$&$Z_2$&$Z_3$&30&16&No\\
$Z_1$&$E_2$&$E_3$&60&10&Yes\\
$Z_1$&$E_2$&$Z_3$&30&16&No\\
$Z_1$&$Z_2$&$E_3$&30&16&No\\
$Z_1$&$Z_2$&$Z_3$&0&26&No\\
\bottomrule
\end{tabular}
\end{table}

For example $(E_1,E_2,Z_3)$ has loads, in the arc order of
Table~\ref{tab:arcs},
\[
 (15,10,15,15,0,0,15,0,15).
\]
Every load is strictly below $x_a+15$, and its cost is $60$.
Thus $60$ is the exact minimum under either congestion reading.
This attainment check and the full table are elementary consequences
of the displayed data; the pinned selected Lean result asserts the
lower bound, not a separately packaged optimum-attainment theorem.
The all-free routing has cost zero and maximum excess $26$, illustrating
that cost alone is also satisfiable. The example makes no claim against
rounding guarantees allowing larger additive error, such as $2D$.

\section{The Lean proof and its verification boundary}

The development uses Lean~4 \cite{Lean4} and Mathlib \cite{Mathlib2020}.
The graph, route lists, rational amounts, loads, and predicates are in
\source{DinitzGargGoemans/Definitions.lean}{Definitions.lean}.
The substantive proofs are in
\source{DinitzGargGoemans/Proof.lean}{Proof.lean}.
Finite carrier instances explicitly list the three commodities, two
route choices, and nine arcs. This permits finite sums to simplify
to exact rational expressions.

Path completeness is proved structurally, not stipulated by making all
binary choices admissible. In the concrete instance both choices are
declared admissible, but \decl{routeEdgesValid} proves their graph
validity and \decl{allSourceTerminalPaths} proves completeness for
arbitrary arc lists. This separation is essential: an incidence-table
counterexample would otherwise leave open whether the real graph
admits an unlisted cheap routing.

The arithmetic proof first identifies the finite universes. It uses
\decl{simp} and \decl{norm_num} for well-formedness, demand sums,
capacity saturation, maximum demand, and fractional cost. The three
backbone-load formulas and
\decl{unsplittableCostEqPaidCount} are proved by cases on the three
route choices. In \decl{boundedRoutingHasTwoPaid}, the hypotheses
for $s\to u,u\to v,v\to w$ are extracted; each of the eight cases
reduces to rational arithmetic, and \decl{linarith} closes the impossible
ones. Coercing the paid-count bound to $\Q$ yields
\decl{boundedUnsplittableCost}. The remaining witness and universal
negations instantiate the property at the concrete instance and combine
$60\le C(q)\le58$.

The statement surface
\source{Challenge.lean}{Challenge.lean} repeats the definitions and
states seven targets with deliberate \decl{sorry} bodies.
It is an interface for statement comparison, not the completed proof.
\source{Solution.lean}{Solution.lean} imports
\decl{DinitzGargGoemans.Proof}, whose import chain goes through
Definitions rather than Challenge. The inspected implementation files
contain no \decl{sorry}, \decl{admit}, \decl{native_decide}, or custom
axiom declaration. A textual inspection by itself does not establish
the transitive axiom footprint.

The pinned comparator configuration selects the seven theorems named
in the registry and ten load, cost, feasibility, rounding, and witness
definitions. It permits only \decl{propext}, \decl{Quot.sound}, and
\decl{Classical.choice}, and enables NanoDa checking. The registry
records successful historical mechanical verification on August~28,
2026, under Lean \decl{v4.33.0}; the Mathlib manifest resolves to
\nolinkurl{db584cd6d46c92f209a44c0f1c829460d327499d}.
Its linked workflow is
\href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/33131019615}{run 33131019615}
\cite{Palomar2026}. These are historical verification records, not a
new kernel or comparator run performed during manuscript preparation.

The boundary of the formal result is therefore explicit. It is a finite
rational counterexample with exhaustive graph-path coverage and exact
cost separation. Interpretation as an ordinary real-valued graph-flow
counterexample uses the same integer incidence and arithmetic, and
does not require choosing any irrational route amounts: the routing
domain is still the same eight assignments. Source alignment, the
conjecture's historical attribution, and prose claims about other work
are scholarly judgments outside the Lean kernel. The development does
not formalize the general Dinitz--Garg--Goemans theorem, algorithmic
complexity, parameterized counterexample families, or every published
variant of the cost conjecture.

\section{Provenance and reproducibility}

This manuscript is a new exposition of the pinned Lean certificate.
The counterexample is credited to Rybin and the GPT-5.6 Pro session he
published; the prior AFP proof document remains a separate Isabelle
artifact \cite{RybinSession,AFP2026}. No prior proof-document text or
figure is reproduced here. The data tables and diagram were prepared
from the inspected Lean definitions, with an independent exact-arithmetic
enumeration used as a numerical cross-check. A matching enumeration is
not a substitute for formal theorem verification.

The repository metadata records GPT-5 agent assistance for the historical
Lean proof engineering. The present manuscript was generated primarily
with OpenAI GPT-6.1 assistance for exposition, source comparison,
bibliographic research, and typesetting. Arthur Freitas Ramos directed
the submission and reports understanding some parts of the manuscript.
No comprehensive personal line-by-line review by Arthur, or complete
understanding by every listed author, is claimed. Model-assisted
manuscript checks should not be read as independent human peer review.

The referenced Lean repository is licensed Apache~2.0, and the AFP entry
has a BSD license. Those artifact licenses remain distinct from this
manuscript's CC BY~4.0 license. The source archive for this article
contains only its \LaTeX{} source and bibliography; it does not bundle
the Lean project or the prior Isabelle document. The immutable source
and registry references identify the formal artifact needed to inspect
or independently reproduce the mathematical verification.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}